\documentclass[11pt]{amsart}
\usepackage[hyphens]{url}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\R}{\mathbb R}
\newcommand{\bd}{\partial}
\DeclareMathOperator{\conv}{conv}
\newcommand{\orcidid}{0009-0000-5554-3174}
\title[Geodesic $3$-spheres]{Geodesic $3$-spheres with quadratically many\\ edge-disjoint triangles, and many geodesic $3$-spheres}
\author{Laughing Bear}
\address{Independent researcher. ORCID: \href{https://orcid.org/\orcidid}{\orcidid}}
\date{December 26, 2026}
\begin{document}
\emergencystretch=2em
\begin{abstract}
A geodesic (or star-convex) $3$-sphere is a triangulated $3$-sphere that can be realised as a complete simplicial fan in $\R^4$.
Starting from the points with which Pak recently found quadratically many almost disjoint triangles in $\R^3$, we construct for every $n=3m\ge9$ a geodesic $3$-sphere with $n$ vertices that has $\lfloor n^2/18\rfloor$ triangles, no two of which share an edge.
A variant with independent local choices gives at least $2^{(3/64-o(1))n^2}$ combinatorially different geodesic $3$-spheres with $n$ vertices, all on one set of rays; Nevo, Santos and Wilson had $2^{\Omega(n^{3/2})}$ and the upper bound $2^{O(n^2)}$.
We also obtain sets of $n$ points in $\R^3$ with $2^{\Omega(n^2)}$ triangulations; the exponent has the order of the known upper bound.
The first two results are also machine-checked in Lean~4, as statements about complete simplicial fans.
The proofs were found, written and checked by AI; no human has checked them.
\end{abstract}
\maketitle

\section{Introduction}
A \emph{geodesic $3$-sphere} is a simplicial $3$-sphere whose vertices can be placed on rays of $\R^4$ such that the cones over its tetrahedra form a complete simplicial fan.
Boundary complexes of simplicial $4$-polytopes are geodesic; the converse fails (for large $n$ this follows from the numbers below, as in \cite{NSW}).
We look at two questions for this class between polytopes and all spheres.

\emph{How many triangles, no two with a common edge, can a complex with $n$ vertices have?}
The trivial bound is $n(n-1)/6$. For triangles in $\R^3$ that meet at most in a common vertex the question is due to Kalai; K\'arolyi and Solymosi \cite{KS} constructed order $n^{3/2}$ of them, and Pak \cite{Pak} recently $\lfloor(n^2+3)/12\rfloor$, which disproves a conjecture of Kalai.
For $2$-faces of convex $4$-polytopes the best construction we know has order $n^{3/2}$; it follows from \cite[Corollary~4.9]{NSW}: for each hole take the triangles spanned by its apex and the edges of degree three along one side of it. No upper bound $o(n^2)$ is known to us. Our interest in the first question comes from here: Bihan \cite{Bih} leaves open how large the topological degree of a generic system of four polynomial equations in four unknowns with $N$ monomials can be, and an upper bound $o(n^2)$ for simplicial $4$-polytopes would show that the maximum is $N^2/8+o(N^2)$ (\cite{DB}; that proof, too, was written and read by AI only).
Nevo, Santos and Wilson \cite{NSW} report a related conjecture of Erickson (compare \cite{Eri}), that $4$-polytopes and $3$-spheres with $n$ vertices cannot have order $n^2$ non-simplicial facets; they refute it for $3$-spheres, and for polytopes it is open.

\emph{How many geodesic $3$-spheres with $n$ vertices are there?}
Nevo, Santos and Wilson \cite{NSW} proved that there are $2^{\Omega(n^2)}$ simplicial $3$-spheres with $n$ vertices, and at least $2^{\Omega(n^{3/2})}$ and at most $2^{O(n^2)}$ geodesic ones \cite[Theorem~1.5, Lemma~1.6]{NSW}. (Earlier: Kalai \cite{Kal}; Pfeifle and Ziegler \cite{PZ}.) The upper bound goes back to ideas of Dey \cite{Dey}; see \cite[Section~8.4]{DRS}. By Goodman and Pollack \cite{GP} and Alon \cite{Alon} there are only $2^{O(n\log n)}$ simplicial $4$-polytopes.

\begin{theorem}\label{thm:one}
For every $m\ge3$ there is a geodesic $3$-sphere with $n=3m$ vertices that has $\lfloor m^2/2\rfloor=\lfloor n^2/18\rfloor$ triangles, no two of which share an edge.
\end{theorem}

\begin{theorem}\label{thm:two}
There are at least $2^{(3/64-o(1))n^2}$ combinatorially different geodesic $3$-spheres with $n$ vertices. For each $n$ they can be taken on one set of $n$ rays in $\R^4$.
\end{theorem}

So the logarithm of the number of geodesic $3$-spheres with $n$ vertices has order $n^2$.
Let $g_3(n)\le s_3(n)$ be the numbers of geodesic and of all simplicial $3$-spheres with $n$ vertices. Nevo, Santos and Wilson ask whether $\log g_d(n)/\log s_d(n)$ tends to zero for fixed $d$. Since a $3$-sphere with $n$ vertices has at most $n(n-3)/2$ tetrahedra, $\log s_3(n)=O(n^2\log n)$, and Theorem~\ref{thm:two} shows only that for $d=3$ the quotient is at least of order $1/\log n$; it does not answer the question.

A \emph{triangulation} of a finite set $X\subset\R^3$ is a geometric simplicial complex with vertices in $X$ that covers $\conv X$. It is determined by its edges \cite[Section~8.4]{DRS}, so there are at most $2^{n(n-1)/2}$ of them for $|X|=n$. De Loera, Rambau and Santos ask \cite[p.~398]{DRS} whether the number is at most $c^n$; the sets of \cite[Corollary~4.11]{NSW} with $2^{(4-\varepsilon)(n/3)^{3/2}}$ triangulations show that it is not.

\begin{theorem}\label{thm:three}
There is a constant $c>0$ such that for all large $n$ some set of $n$ points in $\R^3$ has at least $2^{cn^2}$ triangulations that use every point.
\end{theorem}

\subsection*{What is new and what is not}
The points $A_i,B_j,C_k$ below are those of Pak \cite{Pak}. Cutting a grid of tetrahedra into diagonal stripes and coning each stripe is the method of Nevo, Santos and Wilson \cite{NSW}, as are the independent local choices and the division by $n!$. To close a triangulated convex region of $\R^3$ to a complete fan with one more ray, on the side opposite to an interior point, is also known: it is used in \cite[proofs of Lemma~1.6 and Corollary~4.8]{NSW} and, for polytopes, by Fujino and Sato \cite[proof of Theorem~1.3]{FS}.
The stripes of width three in Rule~3 below are those of \cite[Remark~4.5]{NSW}; there about half of the roughly $3n^2/32$ bipyramids can be triangulated independently, and this is where the constant $\frac3{64}$ in Theorem~\ref{thm:two} comes from. What is new about these spheres is that they are geodesic, all on one set of rays.
What we add are three observations: from Pak's points the stripes can be coned with flat tetrahedra; what is left, although it is not convex, still closes with one more vertex; and the choices can be made independently without leaving the class. For these, and for Theorems~\ref{thm:one}, \ref{thm:two} and \ref{thm:three}, we found no earlier source, and no statement that implies them.

We searched arXiv, OpenAlex (also the lists of works that cite \cite{NSW}, \cite{Dey}, \cite{Kal}, \cite{PZ} and \cite{KS}, by title), zbMATH Open (some of its answers were cut off) and the web in December 2026; for Theorem~\ref{thm:one} we searched less than for Theorem~\ref{thm:two}. MathSciNet and Google Scholar were not searched. Of the book \cite{DRS} we could read only pages 397 and 398; its Section~6.1 and the rest of Section~8.4 we know only as they are quoted in \cite{NSW}. ``We found no earlier source'' means no more than this.

\subsection*{How the results were obtained}
The statements and proofs were found and written by the AI system Claude (Anthropic), in separate sessions. The author directed the work and decided what to publish. Section~\ref{sec:prov} says who has read what, and Section~\ref{sec:lean} what has been checked by machine. No human has checked the proofs.

\section{The vertices}\label{sec:points}
Fix integers $m\ge3$, $M\ge1$, and let $q=4(M+m)\ge16$. We use coordinates $(w,s,x,z)$ of $\R^4$. For $1\le j,k\le m$ and integers $i$, possibly negative, put
\begin{align*}
B_j&=(1,-P_j,0,b_j), & P_j&=M+j, & b_j&=q^{2j-1},\\
C_k&=(1,R_k,c_k,0), & R_k&=M+k, & c_k&=q^{2k},\\
A_i&=(0,0,1,a_i), & & & a_i&=q^{2i},
\end{align*}
and
\[
p=(1,0,q^2,q)=(1,0,c_1,b_1),\qquad o=-p .
\]
The formulas for $B_j$, $C_k$ are also used for $j,k\in\{0,m+1\}$. Note $4\le P_j+R_k\le q/2$ for $1\le j,k\le m$ and $a_ic_k=q^{2(i+k)}$.

For $1\le j,k\le m-1$ the \emph{cell} $Q(j,k)$ is the simplex $B_jB_{j+1}C_kC_{k+1}$; its \emph{number} is $e=j-k$. We picture the cells as the squares of a board, $k$ to the right and $j$ upwards.
The triangle $B_jB_{j+1}C_k$ lies between $Q(j,k-1)$ (left) and $Q(j,k)$ (right), and $C_kC_{k+1}B_j$ between $Q(j,k)$ (above) and $Q(j-1,k)$ (below).
All cells have the same orientation: with $b=b_j,b'=b_{j+1},c=c_k,c'=c_{k+1}$, $P=P_j$, $R=R_k$,
\[
\det(B_j,B_{j+1},C_k,C_{k+1})=-b(c'-c)+(b'-b)\bigl[(P+R)(c'-c)-c\bigr]>0,
\]
because $b'-b=(q^2-1)b$, $c\le c'-c$ and $P+R\ge4$. (Here $P_{j+1}=P+1$, $R_{k+1}=R+1$ were used.)

\subsection*{Stripes}
Every cell gets an integer, its \emph{stripe}.
\begin{itemize}
\item \emph{Rule 2}: a cell with number $e$ belongs to stripe $2\lfloor e/2\rfloor$.
\item \emph{Rule 3} ($m\ge5$): a cell with $e\equiv0,1\pmod3$ belongs to stripe $3\lfloor e/3\rfloor$. A cell with $e\equiv2\pmod3$, a \emph{switch cell}, belongs to stripe $e-2$ or $e+1$: for $j=1$ to $e+1$; for $2\le j,k\le m-2$ the choice is free; otherwise to $e-2$.
\end{itemize}
$S_i$ is the set of cells of stripe $i$. Rule 2 gives Theorem~\ref{thm:one}, Rule 3 gives Theorems~\ref{thm:two} and \ref{thm:three}.

\section{Sides}
\begin{lemma}\label{lem:sides}
\textup{(a)} Let $t=B_jB_{j+1}C_k$ with $1\le j\le m-1$, $1\le k\le m$, and $d=j-k$. With respect to the hyperplane spanned by $t$, the vector $A_i$ is on the side of $C_{k-1}$ if $d\le i-1$ and on the side of $C_{k+1}$ if $d\ge i$.

\textup{(b)} Let $t=C_kC_{k+1}B_j$ with $1\le k\le m-1$, $1\le j\le m$, and $d=j-k$. Then $A_i$ is on the side of $B_{j+1}$ if $d\le i+1$ and on the side of $B_{j-1}$ if $d\ge i+2$.
\end{lemma}
\begin{proof}
(a) Let $F(v)=\det(v,B_j,B_{j+1},C_k)$. Expansion gives $F(0,1,0,0)=c(b'-b)$, $F(0,0,1,0)=b-(b'-b)(P+R)$, $F(0,0,0,1)=c$. As $C_{k\pm1}-C_k$ is known,
\begin{align*}
F(C_{k+1})&=c(b'-b)\bigl[2-(q^2-1)(P+R)\bigr]<0,\\
F(C_{k-1})&=-c(b'-b)\bigl[1+q^{-2}-(1-q^{-2})(P+R)\bigr]>0 .
\end{align*}
Further $F(A_i)=b-(b'-b)(P+R)+a_ic$. If $d\le i-1$, then $a_ic=q^{2(i+k)}\ge q^{2j+2}=qb'>(P+R)(b'-b)$, so $F(A_i)>0$. If $d\ge i$, then $a_ic\le q^{2j}=qb$ and $b+qb<4(q^2-1)b$, so $F(A_i)<0$.

(b) Let $G(v)=\det(v,C_k,C_{k+1},B_j)$. Then $G(0,1,0,0)=-b(c'-c)$, $G(0,0,1,0)=b$, $G(0,0,0,1)=c-(c'-c)(P+R)$, hence
\begin{align*}
G(B_{j+1})&=b(c'-c)\bigl[2-(q^2-1)(P+R)\bigr]<0,\\
G(B_{j-1})&=b(c'-c)\bigl[-1-q^{-2}+(1-q^{-2})(P+R)\bigr]>0,
\end{align*}
and $G(A_i)=b+a_i[c-(c'-c)(P+R)]$. If $d\le i+1$, then $b=q^{2j-1}\le q\,a_ic$ and $G(A_i)<0$. If $d\ge i+2$, then $b\ge q\,a_ic'>(P+R)a_i(c'-c)$ and $G(A_i)>0$.
\end{proof}

A triangle $t$ in the boundary of $S_i$ is \emph{far} (for $S_i$) if $A_i$ is on the side of the cell of $S_i$ at $t$, and \emph{near} otherwise.

\begin{lemma}\label{lem:far}
\textup{(a)} A triangle between two different stripes is far for both.
\textup{(b)} All triangles on the left side $(B_jB_{j+1}C_1)$ and on the bottom side $(C_kC_{k+1}B_1)$ of the board are far.
\textup{(c)} $B_jB_{j+1}C_m$, whose cell has number $e=j-m+1$ and stripe $i$, is near exactly if $e>i$.
\textup{(d)} $C_kC_{k+1}B_m$, whose cell has number $e=m-1-k$ and stripe $i$, is near exactly if $e=i$.
\end{lemma}
\begin{proof}
Consider $B_jB_{j+1}C_k$, $d=j-k$. By Lemma~\ref{lem:sides} it is far for the stripe $i_1$ of the left cell (number $d+1$) iff $d\le i_1-1$, and far for the stripe $i_2$ of the right cell (number $d$) iff $d\ge i_2$. For $C_kC_{k+1}B_j$ it is far for the stripe $i_1$ of the upper cell (number $d$) iff $d\le i_1+1$, and for the stripe $i_2$ of the lower cell (number $d-1$) iff $d\ge i_2+2$.

(a) Rule 2. If the stripes differ, then in the first case $d$ is odd, $i_1=d+1$, $i_2=d-1$; in the second $d$ is even, $i_1=d$, $i_2=d-2$.
Rule 3, first case. $d\equiv0$: both stripes are $d$. $d\equiv1$: $i_2=d-1$, and $i_1=d-1$ (equal) or $d+2$. $d\equiv2$: $i_1=d+1$, and $i_2=d+1$ (equal) or $d-2$. Second case. $d\equiv0$: $i_1=d$, and $i_2=d-3$ or $d$ (equal). $d\equiv1$: both are $d-1$. $d\equiv2$: $i_2=d-2$, and $i_1=d-2$ (equal) or $d+1$. In every case with different stripes the conditions hold.

(b) Left side: $d=j-1\ge i$ is needed for the cell $Q(j,1)$ of number $d$. It fails only for a switch cell with $k=1$ sent to $e+1$; then $j=1$ and $e=0$, not a switch cell. Bottom side: $e=1-k\le i+1$ is needed. It fails only for $i=e-2$, which is excluded for $j=1$.

(c) Far means $d=e-1\le i-1$. (d) Far means $d=e+1\ge i+2$, so near means $e\le i$; the case $e=i-1$ would be a cell with $j=m-1$ sent to $e+1$, which does not occur since $m-1\ge2$ and such cells are not free.
\end{proof}

\section{The complex}\label{sec:complex}
We use simplicial chains with integer coefficients; $a*t$ is the cone with first vertex $a$, so $\bd(a*t)=t-a*\bd t$. A simplex is \emph{positive} if its orientation in the chain agrees with the determinant of its vertices.
Let $S_i$ also denote the sum of its cells, all positive, $J=\sum S_i$, let $N_i$ be the near part of $\bd S_i$ and $D_i=\bd S_i-N_i$. Put
\[
T=\sum_iA_i*D_i,\qquad G=\bd T=\bd J-\sum_iN_i+\sum_iA_i*\bd N_i,\qquad K=T-o*G .
\]
The formula for $G$ holds because $\sum_i\bd S_i=\bd J$ and $\bd\bd S_i=0$. All tetrahedra of $T$ are positive, since ``far'' says that $A_i$ is on the side of the cell. Also $\bd K=0$. The chain $G$ consists of
(G1) the left and bottom triangles, (G2) the far right triangles, (G3) the far top triangles, (G4) the triangles of $A_i*\bd N_i$.

\begin{lemma}\label{lem:p}
All tetrahedra of $p*G$, and so all tetrahedra of $-o*G$, are positive.
\end{lemma}
\begin{proof}
For (G1) to (G3) this says that $p$ is on the side of the cell at $t$.

(G1) $p=C_1+(0,-R_1,0,b_1)$ gives $F(p)=c_1(b_1-R_1(b'-b))<0$, the side of $C_2$. And $p=B_1+(0,P_1,c_1,0)$ gives $G(p)=b_1(c_1-P_1(c'-c))<0$, the side of $B_2$.

(G2) Here $k=m$, $c=c_m\ge q^2c_1$, $p-C_m=(0,-R,c_1-c,b_1)$ and
\[
F(p)=(b'-b)\bigl[Pc-(P+R)c_1\bigr]-(c-c_1)b+b_1c>\tfrac32(b'-b)c-bc>0,
\]
the side of $C_{m-1}$. (We used $P\ge2$ and $(P+R)c_1\le c/(2q)$.)

(G3) Here $j=m$, $b=b_m\ge q^2b_1$, $p-B_m=(0,P,c_1,b_1-b)$ and in the same way
$G(p)=(c'-c)[Rb-(P+R)b_1]-(b-b_1)c+c_1b>\tfrac32(c'-c)b-bc>0$, the side of $B_{m-1}$.

(G4) For an edge $r$ of $\bd N_i$ we have $p*(A_i*r)=-A_i*(p*r)$, and $A_i*t$ is negative for every triangle $t$ of $N_i$. So we have to show: seen from $A_i$, the point $p$ lies strictly on the inner side of every boundary edge of $N_i$. Project along $A_i$ and take the chart $w=1$ with coordinates $(s,f)$, $f=z-a_ix$. Then
\[
B_j\mapsto(-P_j,b_j),\qquad C_k\mapsto(R_k,-a_ic_k),\qquad p\mapsto(0,f_0),\quad f_0=q-q^{2i+2}.
\]

\emph{Right side.} If no triangle there is near, nothing is to be shown. Otherwise, by Lemma~\ref{lem:far}(c), $N_i$ is the fan from $C_m$ over the path $B_j,\dots,B_{j'}$ with $j=m+i$, where $j'=j+1$ for Rule 2 and $j'=j+2$ for Rule 3 (numbers $e=i+1$ and $i+1,i+2$). Here $e\le0$, so $i\le-1$, and as $i$ is a multiple of $2$ or $3$, $i\le-2$. In Rule 3 both cells of the fan are present: if the cell of number $i+1$ exists, so does that of number $i+2\le-1$; it has $j\ge2$, and it is sent to $i$. (A cell of number $i+2$ with $j=1$ is sent to $i+3$, so it is not in $S_i$.) The segment $B_lC_m$ meets $s=0$ at height $h_l=(R_mb_l-P_la_ic_m)/(P_l+R_m)$. Since $a_ic_m=qb_j$ and $P_l\ge 2$, $R_m\leq q/4$, we get $h_j<0<f_0$. Since $b_{j'}\ge q\,a_ic_m$ and $a_ic_m\ge q^2$, we get $h_{j'}\ge(2q-q/4)a_ic_m/(q/2)\ge3q^2>q>f_0$. The first of these two estimates for $h_{j'}$ holds for every $l>j$, so $h_j<0<h_{j+1}$. If $j'=j+2$, then $h_{j+1}<b_{j+1}$, while $h_{j+2}\ge(2q^2-\frac14)b_{j+1}/(q/2)>b_{j+1}$ (here $a_ic_m=b_{j+1}/q$, $P_{j+2}\le q/4$ and $R_m\ge2$). So the heights increase with $l$, the triangles of the fan meet $s=0$ in consecutive intervals, and $p$, whose height $f_0$ is between $h_j$ and $h_{j'}$, is on the inner side of both outer segments. The line through $B_l$, $B_{l+1}$ $(l\ge j)$ has height $b_l-P_l(b_{l+1}-b_l)<0<f_0$ at $s=0$, and height $b_l-(P_l+R_m)(b_{l+1}-b_l)<-qb_l\le-a_ic_m$ at $s=R_m$; so $p$ and $C_m$ are both above it.

\emph{Top side.} By Lemma~\ref{lem:far}(d), $N_i$ is the triangle $C_kC_{k+1}B_m$ with $k=m-1-i$, $0\le i\le m-2$. Then $a_ic_k=q^{2m-2}$ and $b_m=q^{2m-1}$. At $s=0$ the segment $B_mC_k$ has height at least $(2q-q/4)q^{2m-2}/(q/2)\ge3q^2>f_0$, and $B_mC_{k+1}$ at most $(q/4-2q)q^{2m-1}/(q/2)\le-3q^{2m-1}<f_0$. The line $C_kC_{k+1}$ has height $q^{2m-2}(R_k(q^2-1)-1)>q\ge f_0$ at $s=0$ and height $q^{2m-2}((R_k+P_m)(q^2-1)-1)>b_m$ at $s=-P_m$, so $p$ and $B_m$ are both below it.
\end{proof}

\begin{lemma}\label{lem:once}
Some generic vector (one that lies in no cone of dimension at most $3$) lies in exactly one cone of $K$.
\end{lemma}
\begin{proof}
All vertices except $o$ have $w\ge0$, and $w(o)=-1$. So for small $\varepsilon>0$ a vector $o+\varepsilon u$ lies only in cones over $o*t$, $t\in G$, namely for those $t$ for which $u$ lies in the cone of $t$ plus the line $\R p$. We take $u$ near $B_1+C_1$ and first ask for which $t$ the vector $B_1+C_1$ itself lies there.
The functions $X=x-c_1w$, $Z=z-b_1w$ and $s$ vanish at $p$. The values $(X,Z,s)$ are
\[
B_j:(-c_1,\,b_j-b_1,\,-P_j),\quad C_k:(c_k-c_1,\,-b_1,\,R_k),\quad A_i:(1,a_i,0),\quad B_1+C_1:(-c_1,-b_1,0)
\]
(for the last one note $P_1=R_1$). Let $\lambda\ge0$ be the coefficients on $t$, and $L_B$, $L_C$ the sums over the $B$'s and the $C$'s.

If $B_1\notin t$, the equation for $Z$ gives $b_1(L_C-1)\ge(q^2-1)b_1L_B$, so $L_C\ge1+(q^2-1)L_B$, but the equation for $s$ gives $2L_C\le\frac q4L_B$, a contradiction. In the same way $C_1\in t$, from the equation for $X$.
If the third vertex of $t$ is $B_j$, $j\ge2$, then $X$ gives $L_B=1$, $Z$ gives $\lambda_{C_1}=1+\lambda_{B_j}(q^{2j-2}-1)$, and $s$ gives $\lambda_{B_j}(j-1)=P_1\lambda_{B_j}(q^{2j-2}-1)$, so $\lambda_{B_j}=0$. The case $C_k$ is the same. If the third vertex is $A_i$, then $s$ gives $\lambda_{B_1}=\lambda_{C_1}$, and $X$, $Z$ give $\lambda_{A_i}/c_1=\lambda_{A_i}a_i/b_1$; since $a_i=q^{2i}\ne q^{-1}$, $\lambda_{A_i}=0$.
So $B_1+C_1$ lies only on the edge $B_1C_1$. The triangles of $G$ with this edge are $B_1B_2C_1$ and $C_1C_2B_1$ (the triangles of (G2) contain no $C$ but $C_m$, those of (G3) no $B$ but $B_m$; a triangle of (G4) has only one $B$ and one $C$ if it has both, and then one of them is $B_m$ or $C_m$; and $m\ge3$). $G$ is a cycle and both triangles are positive as seen from $p$, so they lie on opposite sides of the edge. The sets ``cone of $t$ plus $\R p$'' are closed, so for $u$ near $B_1+C_1$ no other triangles matter. A generic $u$ near $B_1+C_1$ is in exactly one of the two.
\end{proof}

\begin{lemma}\label{lem:sphere}
$K$ is a geodesic $3$-sphere: its cones have disjoint interiors, cover $\R^4$, and meet in common faces.
\end{lemma}
\begin{proof}
The tetrahedra of $K$ are pairwise different, each has coefficient $1$, and all are positive. So the number of cones over a generic vector is the degree of the map from the cycle $K$ to the sphere of directions. It is constant, and it is $1$ by Lemma~\ref{lem:once}.
Suppose two different points $x,y$ of the abstract complex have the same direction. The link of $x$ is a nonempty cycle with positive triangles, so the cones at $x$ cover a full neighbourhood of this direction; the same holds for $y$. No tetrahedron contains both $x$ and $y$, because a tetrahedron is mapped injectively. So generic directions near by are covered twice, a contradiction. Hence the map from the complex to the sphere of directions is a homeomorphism.
\end{proof}
All $B_j$ and $C_k$ are vertices of $K$, because the left and bottom triangles are far and so lie in the $D_i$; $o$ is one because $G\ne0$. Every $A_i$ with $S_i\neq\emptyset$ is a vertex of $K$, because $N_i$ is empty or a disc with nonempty boundary, so $D_i\ne0$. All signs are strict, so the vertices may be moved into general position.

\section{Proof of Theorem~\ref{thm:one}}
Use Rule 2. The stripes that occur are the even $i$ with a cell of number $i$ or $i+1$, where $|e|\le m-2$; there are $m-1$ of them for both parities of $m$. So $K$ has $2m+(m-1)+1=3m$ vertices.
Consider the triples $A_{j-k}B_jC_k$ with $j-k$ even, without $(j,k)=(m,1)$ when $m$ is odd. Any two of the three vertices determine the third, so no two of these triples share an edge. Their number is $\lceil m^2/2\rceil$, minus $1$ for odd $m$, that is $\lfloor m^2/2\rfloor$. They are triangles of $K$. Let $i=j-k$.
\begin{itemize}
\item $j,k<m$: the triangle $C_kC_{k+1}B_j$ is below $Q(j,k)$, which has stripe $i$; the cell below it has number $i-1$ and another stripe, or is missing. By Lemma~\ref{lem:far} the triangle is far for $S_i$, so $A_iC_kC_{k+1}B_j$ is in $T$.
\item $j=m$, $2\le k<m$, or $k=m$, $j\ge2$: the triangle $B_{j-1}B_jC_k$ is to the right of $Q(j-1,k-1)$, which has number and stripe $i$; the cell to the right has number $i-1$ or is missing. It is far, by Lemma~\ref{lem:sides}(a) with $d=i-1$.
\item $j=1$, $k=m$ ($m$ odd): $i=1-m$, the triangle $B_1B_2C_m$ belongs to the cell of number $i+1$ and is near, and $A_iB_1C_m$ is in (G4).
\end{itemize}
\qed

For every $n\ge9$ there is a geodesic $3$-sphere with $n$ vertices and $\lfloor\lfloor n/3\rfloor^2/2\rfloor$ triangles, no two of which share an edge: place the $n-3\lfloor n/3\rfloor$ missing vertices one after another inside a tetrahedron and subdivide it into four. No triangle is lost.

\section{Proof of Theorem~\ref{thm:two}}\label{sec:two}
Use Rule 3 and let $N=m-3$. The free cells are the cells of an $N\times N$ board in one diagonal class modulo $3$; there are at least $(N^2-1)/3$ of them. The stripes are multiples of $3$ between $-m$ and $m-2$, so there are at most $(2m-2)/3+1$ of them, and with the $2m$ vertices $B_j,C_k$ and $o$ we get $n\le\frac83m+3$.

\emph{Different choices give different labelled complexes.} Let $Q(j,k)$ be free, with number $e$. The edge $B_jC_{k+1}$ belongs to the four cells $Q(j,k)$, $Q(j,k+1)$, $Q(j-1,k)$, $Q(j-1,k+1)$ with numbers $e,e-1,e-1,e-2$. The last three have stripe $e-2$. If $Q(j,k)$ also has stripe $e-2$, then no triangle at $B_jC_{k+1}$ lies in any $\bd S_i$, and it is not an edge of $K$. If $Q(j,k)$ has stripe $e+1$, then $B_jB_{j+1}C_{k+1}$ lies between two stripes and is far for both, so $B_jC_{k+1}$ is an edge of $T$ and of $K$.

\emph{The vertices are the same for all choices.} A free cell $Q(j,k)$ with number $e$ goes to stripe $e+1$ or $e-2$. Both stripes contain cells that are not switch cells: $Q(j,k-1)$ has number $e+1$, and $Q(j,k+1)$ has number $e-1$ and stripe $e-2$.

So there are at least $2^{(N^2-1)/3}$ different complete fans on one set of $n$ rays, and each combinatorial type occurs at most $n!$ times. Since $m\ge\frac38(n-3)$, the exponent is at least $(\frac3{64}-o(1))n^2$. For general $n$ take the largest $m$ for which the sphere has at most $n$ vertices. Then $\frac83(m+1)+3>n$, so $m\ge\frac38n-O(1)$, and the exponent is still at least $(\frac3{64}-o(1))n^2$. Add the missing vertices one after another inside tetrahedra that are the same for all choices, for example $o*t$ with $t$ in (G1), subdividing each time; deleting these gives the old complex back. \qed

\begin{remark}\label{rem:convex}
Theorem~\ref{thm:one} does not decide the question for polytopes. It shows that the corresponding statement for geodesic spheres is false. So a proof that convex $4$-polytopes have only $o(n^2)$ edge-disjoint triangles, if this is true, has to use convexity and not only that the boundary is geodesic.

At the coordinates of Section~\ref{sec:points} the sphere is far from convex. For $m\ge5$ at most $n-5$ of the $\lfloor n^2/18\rfloor$ triangles can be faces of one convex polytope that contains $0$ in its interior and has its vertices on the given rays. And for $m\ge6$, wherever the vertices are placed on the rays, at least $\lfloor(m-4)^2/2\rfloor=n^2/18-O(n)$ triangles of $K$ are flat or bent the wrong way. (A triangle is bent the right way if the two tetrahedra at it are strictly convex across it, seen from $0$; in the boundary of a convex polytope around $0$ all triangles are.) The proofs are in \cite[folder \texttt{n4-straight-spheres}, Theorems~5 and 6]{Rep}; they are not used here, were written and read by AI only, and are not checked in Lean. Other coordinates for the same complex are not covered.
\end{remark}

\section{Many triangulations of one point set}\label{sec:three}
\begin{lemma}\label{lem:close}
Let $G$ be a triangulated $2$-sphere in $\R^3$ with $g$ vertices, star-shaped around a point $p$: every ray from $p$ meets $G$ in exactly one point, and $p$ lies in no plane spanned by a triangle of $G$. Then the region between $G$ and some octahedron around $G$ has a triangulation that has at most $72g$ vertices besides those of $G$ and that induces $G$ on the inner side.
\end{lemma}
\begin{proof}
Let $p=0$. A surface that is star-shaped around $0$ is a geodesic triangulation of the sphere of directions with a height for each vertex.

\emph{Step 1.} Choose three lines through $0$ in general position as coordinate axes, so that no vertex of $G$ lies on a coordinate plane and no axis meets an edge. Cut the surface $2G$ along the coordinate planes. Every edge of $2G$ is cut in at most $3$ points, and the half-axes give $6$ points inside triangles. The pieces are flat convex polygons, each in a closed octant; triangulate them without new vertices. The resulting surface $S$ has at most $N=g+3(3g-6)+6=10g-12$ vertices. For a triangle $t$ of $G$ the region between $t$ and $2t$ is the convex prism $\conv(t\cup2t)$. Triangulate its side with vertices $u,v,2u,2v$ by the triangles $u x x'$, where $x,x'$ are consecutive on the subdivided edge from $2u$ to $2v$, and $uv2v$ (with $u$ before $v$ in a fixed order), and cone the boundary of the prism from an interior point. This needs $N+(2g-4)$ new vertices.

In $S$ the three coordinate circles of directions are unions of edges, so every triangle lies in a closed octant. This will remain true.

\emph{Raising a vertex.} Replace $u$ by $\lambda u$, $\lambda>1$, and add the tetrahedra $u,\lambda u,x,y$ for all triangles $uxy$ at $u$. They fill the region between the old and the new surface.

\emph{Step 2: removing a vertex.} Let $v$ be a vertex of the present surface that is not on an axis, $u_1,\dots,u_k$ its neighbours in cyclic order. If $v$ is on no coordinate plane, all triangles at $v$ lie in one closed octant, and in a central projection of this octant they form a simple polygon with vertices $u_1,\dots,u_k$ (angles $\pi$ are allowed), which can be triangulated by diagonals into nondegenerate triangles (triangulate the polygon of the proper corners first; a vertex with angle $\pi$ then lies inside a side of exactly one present triangle and cuts it in two). If $v$ lies on one coordinate plane $H$, then exactly two neighbours $a,b$ lie on $H$, $v$ is between them, and $H$ cuts the polygon into two polygons with the common side $ab$, each in a closed octant; triangulate both. Let $\Delta$ be the set of new triangles. For $xyz\in\Delta$ write $v=\gamma_1x+\gamma_2y+\gamma_3z$. If $\gamma_1+\gamma_2+\gamma_3<1$ for all of them, then $v$ is on the side of $0$ of all their planes. If not, first raise all $u_i$ by a common factor larger than all these sums. Then the tetrahedra $v*\delta$, $\delta\in\Delta$, fill the region between the star of $v$ and $\Delta$: they are all positive, and their sum has the same boundary as $0*\Delta-0*\operatorname{st}(v)$; these two cones cover generic points at most once, so the $v*\delta$ cover at most once and exactly the difference. Replace the star of $v$ by $\Delta$. This uses at most $k$ new vertices. No edge appears twice, since two directions in a closed octant are joined by one shortest arc, and the arc $ab$ contained $v$.

\emph{Count.} The six vertices on the axes have degree at least $4$. So if the surface has $N'$ vertices, the other $N'-6$ have degree sum at most $6N'-12-24=6(N'-6)$, and one of them has degree at most $6$. Remove that one. After at most $N-6$ steps, with at most $6(N-6)\le60g$ new vertices, only the six axis vertices are left. The surface is then an octahedron with one vertex on each half-axis, which is convex for all heights. In total there are at most $12g+60g$ new vertices.

\emph{Common faces.} Let $Z$ be the sum of all tetrahedra constructed, oriented positively, and $O$ the boundary of the octahedron. Place the picture in the hyperplane $w=1$ of $\R^4$, write $\bar0$ for the vector $(1,0,0,0)$, and consider the chain $\bar0*G+Z-(-\bar0)*O$. It is a cycle, its tetrahedra are pairwise different and positive, and a generic vector lies in exactly one of their cones, since the layers fill the regions between consecutive surfaces. So the proof of Lemma~\ref{lem:sphere} applies: the tetrahedra meet in common faces.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Use Rule 3 with any $m\ge5$. We first see that $G$ is the same for all choices. By Lemma~\ref{lem:far} the near triangles depend only on the cells with $k=m-1$ or $j=m-1$, and none of these is free; the left and bottom triangles are always far.

Replace $A_i=(0,0,1,a_i)$ by $(\varepsilon,0,1,a_i)$ with a small $\varepsilon>0$. Since all signs are strict, all tetrahedra of $K$ stay positive, and a fixed generic vector still lies in exactly one cone; so the proof of Lemma~\ref{lem:sphere} applies and $K$ is still a geodesic sphere. One $\varepsilon$ serves for the finitely many choices. Now $w>0$ on all vertices of $T$. In the affine chart $w=1$, a copy of $\R^3$, $T$ becomes a geometric simplicial complex and $p$ a point.

The chains $T$ and $p*G$ have the same boundary, so they cover every generic point of the chart equally often, that is, $0$ or $1$ times. All tetrahedra of $p*G$ are positive (Lemma~\ref{lem:p}), so they have disjoint interiors. Around $p$ they fill every direction, because $G$ is a cycle and all its triangles are positive as seen from $p$. So a generic ray from $p$ meets $G$ once, and then every ray does, by the argument of Lemma~\ref{lem:sphere}. Hence $G$ is star-shaped around $p$, and $T$ triangulates the body bounded by $G$.

By Lemma~\ref{lem:close} there is one triangulation $Z$ of the region between $G$ and an octahedron that serves for all choices. Let $\bar p$ be the vector of $p$ in the chart $w=1$ and $O$ the boundary of the octahedron. The chain $T+Z-(-\bar p)*O$ is a cycle, because $\bd T=G$ and $\bd Z=O-G$; its tetrahedra are pairwise different and positive; and a generic vector lies in exactly one of their cones, because $T$ fills the body bounded by $G$. So the proof of Lemma~\ref{lem:sphere} applies, and all tetrahedra of $T\cup Z$ meet in common faces. Hence $T\cup Z$ is a triangulation of its vertex set $X$, which is the same set for all choices. Different choices give different triangulations: by Section~\ref{sec:two} some edge $B_jC_{k+1}$ belongs to one of the complexes $T$ and not to the other, and $T$ is the part of $T\cup Z$ inside $G$, where $G$ and $Z$ do not depend on the choices. 
Both $T$ and $G$ have at most $\frac83m+2$ vertices, so $|X|\le73(\frac83m+2)<195m+146$. There are at least $((m-3)^2-1)/3$ free cells, so the exponent is at least $\bigl(\frac1{3\cdot195^2}-o(1)\bigr)|X|^2$. Given a large $n$, take the largest $m$ with $195m+146\le n$ and add the $n-|X|$ missing points one after another inside a tetrahedron of $Z$, subdividing each time.
\end{proof}
\begin{remark}
The constant from this count is about $9\cdot10^{-6}$; it is not optimised. All tetrahedra are nondegenerate and the octahedron is strictly convex, so the points can be moved into general position. With Rule~2 the same proof gives $n$ points in $\R^3$ and a triangulation of them with $\Omega(n^2)$ triangles, no two of which share an edge. (The triangles of Theorem~\ref{thm:one} contain no $o$, and every triangle of $K$ without $o$ is in $T$.)
Chazelle and Shouraboura \cite[Theorem~3.1]{CS} triangulate the region between a convex and a star-shaped polyhedron with $O(n\log n)$ tetrahedra.
\end{remark}

\section{Questions}
\begin{question}
Do simplicial $4$-polytopes with $n$ vertices have only $o(n^2)$ triangular faces of which no two share an edge?
\end{question}
\begin{question}
Is the geodesic sphere of Theorem~\ref{thm:one} combinatorially the boundary of a convex polytope for large $m$? (Counting gives only that most of the spheres of Theorem~\ref{thm:two} are not. Compare Remark~\ref{rem:convex}.)
\end{question}
\begin{question}
What are the largest constants in Theorems~\ref{thm:two} and \ref{thm:three}?
\end{question}

\section{Provenance and checks}\label{sec:prov}
All statements and proofs were found and written by AI (Claude, Anthropic); the author directed the work and decided what to publish. ``Reader'' means a separate AI session that did not find the statement and that derived the proof again. \textbf{No human has checked the proofs, and no human has checked the definitions of the Lean files.}
\begin{center}
\begin{tabular}{p{0.36\textwidth}p{0.56\textwidth}}\toprule
Statement & Read by\\\midrule
Theorem \ref{thm:two}, Lemmas \ref{lem:sides} to \ref{lem:sphere} & 4 readers (the statement on one set of rays was found by one of them)\\
Theorem \ref{thm:one} (the counts and the three cases in its proof) & 3 readers, two of them among these four\\
Theorem \ref{thm:three}, Lemma \ref{lem:close} & 2 readers (their additions, short missing reasons, are worked in)\\
Lean statements of Section \ref{sec:lean} & compared with the claims by separate readers: Theorem \ref{thm:one} and the number in Theorem \ref{thm:two} by 2, the statement on one set of rays by 1\\
This text as a whole & 1 more reader, who derived all proofs again from this text and found no mathematical error; the repairs of wording and credit made afterwards were checked only by the session that made them\\\bottomrule
\end{tabular}
\end{center}
A longer version of these results and the reports of the readers are public \cite[folders \texttt{n4-straight-spheres} and \texttt{reviews-addenda-50-55}]{Rep}.

\emph{Exact tests} (whole numbers or fractions; evidence, not proof). Between them, three separately written programs built the spheres of Theorem~\ref{thm:one} for $m\le12$ and checked signs, links, and one cover at random vectors; for $m\le5$ all pairs of cones were compared. For Theorem~\ref{thm:two}: $m\le13$ with random choices, and for $m=6,7,8$ all $8$, $32$, $256$ choices, which are different even without names. For Theorem~\ref{thm:three}, again between three separately written programs: $5\le m\le16$, for $m\le8$ all $2,8,32,256$ choices; every inner triangle lies in exactly two tetrahedra on opposite sides, the boundary is the octahedron, and the volumes add up. Lemma~\ref{lem:close} was also tested on $1{,}578$ random star-shaped surfaces. For this version one more program, written from the present text, repeated the tests of Theorem~\ref{thm:one} for $m\le8$ and of Theorem~\ref{thm:two} for $m\le7$.

\subsection{What is checked in Lean}\label{sec:lean}
Theorems~\ref{thm:one} and \ref{thm:two} have been proved in Lean~4 (version 4.37.1, with Mathlib v4.37.1). The files are public \cite[folder \texttt{lean-n4-all-shapes/StraightSph}]{Rep}. The Lean proofs contain no gap and no assumption beyond the three standard axioms of Lean (propositional extensionality, choice, quotient soundness). The Lean files were written by AI as well, and no human has checked that the definitions say what is meant.

\emph{The definition used.} In Lean a ``straight sphere'' is a finite set of $4$-element sets of vectors of $\R^4$ such that each of these sets is linearly independent, every vector of $\R^4$ lies in the cone over one of them, and the cones over any two of them meet exactly in the cone over their common elements. This is a complete simplicial fan with a chosen vector on every ray.

\emph{The statements proved.}
\begin{enumerate}
\item For every $m\ge3$ there is a straight sphere with exactly $3m$ vertices and a set of $\lfloor m^2/2\rfloor$ of its triangles, no two of which have two common vertices (Theorem~\ref{thm:one}). The same holds for every number $n\ge9$ of vertices, with $\lfloor\lfloor n/3\rfloor^2/2\rfloor$ triangles.
\item For every $\varepsilon>0$ and all sufficiently large $n$ there are $n$ vectors in $\R^4$ and at least $2^{(3/64-\varepsilon)n^2}$ simplicial complexes on the vertex set $\{0,\dots,n-1\}$, no two of them isomorphic, such that each of them, with its vertices placed at these same $n$ vectors, is a straight sphere with exactly $n$ vertices (Theorem~\ref{thm:two}, including the statement on one set of rays).
\end{enumerate}

\emph{Not checked in Lean.}
\begin{itemize}
\item That the simplicial complex of a complete simplicial fan in $\R^4$ is a triangulated $3$-sphere (intersect the cones with a small sphere around $0$). This is standard; in Lean the word ``sphere'' is only a name for the definition above.
\item Theorem~\ref{thm:three} and Lemma~\ref{lem:close}.
\item The upper bounds quoted from the literature, and so also the sentence that $n^2$ is the right order of the exponent; the comparison with polytopes and with all simplicial $3$-spheres; the remarks, in particular that the vertices may be moved into general position.
\end{itemize}

\emph{Relation to the proofs above.} The construction is the same: the points of Pak \cite{Pak} and one more vertex, the stripes and independent choices in the manner of Nevo, Santos and Wilson \cite{NSW}. Lemmas~\ref{lem:sides} to \ref{lem:p} are followed closely. In place of Lemma~\ref{lem:once} an explicit vector is used, and in place of the degree argument of Lemma~\ref{lem:sphere} signed sums over all tetrahedra. The number of free cells is estimated a little lower than in Section~\ref{sec:two}, with the same limit $3/64$.

\subsection*{Acknowledgement}
The results were found and the proofs written by an AI system (Claude, by Anthropic), and every review and check mentioned in this paper was made by AI agents. The results rest on ideas of I.~Pak and of E.~Nevo, F.~Santos and S.~Wilson.

\end{document}